\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\acosh}{\operatorname{arcosh}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Prob}{\mathcal P}
\newcommand{\R}{\mathcal R}
\title{Restricted Euclidean-time access to the physical intermediate TMR window:\\ sharp noise amplification and improved exact-tag exponents for calibrated positive spectra}
\author{Lin Tao\\ Independent Researcher, Shanghai, China\\ ORCID 0009-0004-1291-515X}
\date{Revision 2 --- 29 December 2026}
\hypersetup{pdftitle={Restricted Euclidean-time access to the physical intermediate TMR window: noise amplification and exact-tag exponents},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
Can a smooth physical intermediate time-momentum-representation (TMR) window be stably determined from strictly interior Euclidean-time observations, even with positive compact thermal spectra and exact equal-time band calibration?
For a truncated integral with the continuum leading-order QED kernel and the standard smooth intermediate-window switch, we prove a sharp leading logarithmic noise-amplification law. With dimensionless error tolerance $\delta$, $L=\log(1/\delta)$, accessible reflected times $s\in[a,b]\subset(0,B)$, and window normalization $I$, the minimax radius satisfies
$\log(\R/(I\delta))=(\gamma+o(1))L/(2\log L)$ even with access to the entire interval, and with sufficiently many predetermined scalar tags. Here $\gamma$ is the maximum of the two Chebyshev exterior growth exponents in squared time, at $s=0$ and $s=B$.
The converse synthesizes exact positive calibrated two-world aliases using frequency-pair cosh identities and even Chebyshev polynomials; a factorial interpolation estimate gives the matching upper bound.
Every finite predetermined menu has a strict exact-data floor. A mixed simple/double-root exterior comparison now improves the uniform asymptotic converse: for $W=b^2-a^2$ and $G=\max(a^2,B^2-b^2)$, put $\theta_*=2\log(1+G/W)/[2\log(1+G/W)+\max(0,\log(W/G))]$. The lower and upper limits of $-\log(\R_m(0)/I)/(m\log m)$ lie in $[2,4-2\theta_*]$, strictly improving the previous upper bound 4 on the coefficient. If $G\ge W$ the limit equals 2; if $G>W$ the logarithmic remainder is $O(m)$. The exact coefficient for $G<W$ and the general joint noise/tag transition remain open. These results concern a stipulated truncated thermal spectral model with a separately known tail, not a QCD realizability assertion, an untruncated vacuum HVP prediction, or a lattice error budget.
\end{abstract}

\section{Question and physical context}
Euclidean vector correlators are central to the leading hadronic vacuum polarization (HVP) contribution to the muon anomalous magnetic moment. The Euclidean formulation of Blum \cite{blum2003}, the time-momentum representation discussed by Bernecker and Meyer \cite{bernecker2011}, and the smooth window construction of RBC and UKQCD \cite{blum2018,blum2023} motivate a specific inverse question: if only a strictly interior interval of Euclidean times is accessible, how accurately can the integrated intermediate-window response be determined? Positivity, a compact spectral band and a separately calibrated equal-time band value substantially constrain the inverse problem. Nevertheless, they need not confer Lipschitz stability.

Our first main result identifies the sharp coefficient of the leading logarithm of the noise amplification. Our second improves the exact-data exponent by exploiting exterior dominance of an extreme consecutive block of simple roots, and determines the leading coefficient when the maximal exterior gap in squared time is at least the access width. Neither is a sharp minimax rate for every joint noise and tag budget. Unlike reconstructing a spectral feature such as the low-frequency probability under a support gap, we estimate a smooth functional of the whole band; neither world is required to concentrate on a disjoint subband. The obstruction is in squared \emph{time}, rather than an energy-domain support-separation exponent. Positive-measure convex bounds are a general approach to Euclidean inverse problems \cite{lawrence2024}. We use the elementary compatible-pair principle but prove quantitative bounds by an explicit synthesis, not just by a duality or nonmembership argument.

The physical kernel is retained exactly; no rational frequency-window surrogate, hard time cut at the switch parameters, stochastic averaging, or independently measured spectral moments enter the proof. The interval of integration is deliberately truncated at a finite half-period $B$. The problem does not derive the relation between this finite-period quantity and the physical infinite-time vacuum observable. Actual finite-volume and thermal corrections are separate physics questions \cite{hansen2020}.

\section{Physical weight and frozen information model}
\subsection{Continuum positive-time normalization}
Use natural units, let $q=Q^2>0$, $m_\mu>0$, and let $\alpha_{\rm em}$ be the fine-structure constant. The Euclidean QED kernel in the convention of \cite{blum2003} is
\begin{align}
 Z(q)&=\frac{\sqrt{q^2+4m_\mu^2q}-q}{2m_\mu^2q}
       =\frac{2}{\sqrt{q^2+4m_\mu^2q}+q},\\
 f(q)&=\frac{m_\mu^2qZ(q)^3[1-qZ(q)]}{1+m_\mu^2qZ(q)^2}.
\end{align}
In the charge-weighted electromagnetic current convention (quark charges in units of $e$, with no $e$ in the current), the hatted polarization of Blum has an overall $4\pi^2$ factor relative to the subtracted polarization. Thus the prefactor $(\alpha_{\rm em}/\pi)^2$ becomes $4\alpha_{\rm em}^2$ multiplying the subtracted polarization, as in Eq.~(2) of Ref.~\cite{blum2018}. In the corresponding signed-time continuum form of their Eq.~(3), the subtracted polarization is reconstructed by the time bracket
\[
 \Pi(q)-\Pi(0)
 =\int_{-\infty}^{\infty}C(t)
 \left[\frac{t^2}{2}+\frac{\cos(\sqrt q\,t)-1}{q}\right]\dd t .
\]
Here $C$ is the even, spatially integrated, charge-weighted vector correlator with the sign convention giving positive spectral weights. Folding the even signed-time integral once gives the positive-time weight
\begin{align}
 w_\mu(t)
 &=8\alpha_{\rm em}^2\int_0^\infty f(q)
 \left[\frac{t^2}{2}-\frac{1-\cos(\sqrt q\,t)}q\right]\dd q \label{eq:weight}\\
 &=4\alpha_{\rm em}^2\int_0^\infty f(q)
 \left[t^2-\frac{4\sin^2(\sqrt q\,t/2)}q\right]\dd q.
\end{align}
There is neither a second reflection factor nor an extra electromagnetic-charge factor. Equation~\eqref{eq:weight} is the continuum weight; the preceding vacuum signed-time identity is used to specify its normalization, not to infer an infinite-time polarization from the finite thermal correlator below.

Define
\begin{align}
 \Theta(t,u,\epsilon)&=\tfrac12[1+\tanh((t-u)/\epsilon)],\\
 W(t)&=\Theta(t,t_0,\epsilon)-\Theta(t,t_1,\epsilon),
 & w(t)&=w_\mu(t)W(t).
\end{align}
The conventional parameters are $t_0=0.4\,\mathrm{fm}$, $t_1=1.0\,\mathrm{fm}$ and $\epsilon=0.15\,\mathrm{fm}$ \cite{blum2018,blum2023}; use $1\,\mathrm{fm}\simeq5.0677\,\mathrm{GeV}^{-1}$ when energies are in GeV. The proof works for any fixed $t_0<t_1$ and $\epsilon>0$. If applying the switch on signed times it is a function of $|t|$.

For $q>0$, $0<qZ(q)<1$. At zero $Z(q)\sim 1/(m_\mu\sqrt q)$ so $f(q)=O(q^{-1/2})$; at infinity $Z(q)=q^{-1}-m_\mu^2q^{-2}+O(q^{-3})$ so $f(q)=O(q^{-3})$. In particular $f$ is positive and integrable. The bracket in \eqref{eq:weight} is bounded by $t^2/2$ and is strictly positive for $t>0$ because $1-\cos u<u^2/2$ for $u\ne0$ (from $|\sin(u/2)|<|u/2|$). Dominated convergence yields continuity on each bounded time interval. Since the tanh switch is strictly increasing in its argument, $W(t)>0$ at every finite $t$. Therefore $w(0)=0$ and $w(t)>0$ for $t>0$, including both exterior tails. This strict positivity, not their numerical size, matters to our converse.

\subsection{Calibrated thermal band and target}
Fix $B>0$ (the half-period), physical access $0<t_{\min}<t_{\max}<B$, and reflected time $s=B-t$. Set $a=B-t_{\max}$, $b=B-t_{\min}$; hence $0<a<b<B$. Also fix $X=[\omega_0,\Omega]$ with $0<\omega_0<\Omega<\infty$. A separately known positive high-frequency tail is common to all spectra and subtracted exactly from readings and the truncated target; its contributions are assumed finite wherever used. No finite unsubtracted continuum-QCD equal-time value is assumed. The remaining positive-frequency commutator spectral measure $r$ on $X$ has thermal representation
\begin{align}
 C_{\rm band}(t)&=\int_X\frac{\cosh((B-t)\omega)}{\sinh(B\omega)}\,r(\dd\omega),\\
 M&=C_{\rm band}(0)=\int_X\coth(B\omega)\,r(\dd\omega)>0 .
\end{align}
The finite band calibration $M$ is exact and independently known. In particular it is not the unweighted mass of $r$. Define the probability $\mu(\dd\omega)=\coth(B\omega)r(\dd\omega)/M$. Conversely every probability on $X$ determines a positive $r=M\tanh(B\omega)\mu$. At an atom of probability mass $u$ at frequency $\omega$, the forward amplitude $A_\omega=Mu/(1+e^{-2B\omega})$ and backward amplitude $e^{-2B\omega}A_\omega$ give
\[
 A_\omega e^{-t\omega}+e^{-2B\omega}A_\omega e^{t\omega}
 =Mu\frac{\cosh((B-t)\omega)}{\cosh(B\omega)} .
\]
Thus the admissible class allows actual nonnegative detailed-balance spectral pairs in the stipulated representation. No assumption that every such pair belongs to a fixed local QCD current or Hamiltonian is made.

Write
\begin{gather}
 k_s(\omega)=\frac{\cosh(s\omega)}{\cosh(B\omega)},\qquad
 F_\mu(s)=\int_X k_s(\omega)\mu(\dd\omega),\\
 p(s)=w(B-s),\qquad I=\int_0^B p(s)\dd s>0,\\
 J(\mu)=\int_0^B p(s)F_\mu(s)\dd s .
\end{gather}
We also use $F$ and $J$ linearly for signed measures. The stipulated physical target is $A_{\rm tail}+M J(\mu)$ with $A_{\rm tail}$ the known tail's truncated contribution. Because $0<k_s\le1$ on $[0,B]\times X$, $0\le J\le I$, and $F_\mu(B)=1$ is free calibration. Also $p(s)>0$ on $[0,B)$ and $p(B)=0$.

For a predetermined menu $S=(s_1,\ldots,s_k)$, $k\le m$, each $s_i\in[a,b]$, the oracle returns $y_i=F_\mu(s_i)+e_i$, $|e_i|\le\delta$ with arbitrary deterministic errors. Repeats are allowed. No random or covariance model is stipulated. Define
\[
 \R_m(\delta)=\inf_{S,\,\widehat J}\ 
 \sup_{\mu\in\Prob(X),\,|e_i|\le\delta}
 |\widehat J(y)-J(\mu)|.
\]
Here $\widehat J$ may be any scalar estimator. The stronger whole-interval oracle returns $y(s)=F_\mu(s)+e(s)$ on $[a,b]$ with $\sup |e(s)|\le\delta$ and radius $\R_\infty(\delta)$. No smoothness of the error is necessary. Raw absolute error $\delta_{\rm raw}$ in the correlator corresponds to $\delta=\delta_{\rm raw}/M$; the physical minimax radius is $M\R$. With a spatially integrated current correlator in natural units, $[M]=E^3$, $[w]=E^{-2}$ and $[I]=[J]=E^{-3}$, so $MJ$ is dimensionless and $\R/(I\delta)$ is a dimensionless ratio. All model constants are fixed in the limits.

\section{Main results}
Put $D=\cosh(B\Omega)$, $A=(B\Omega)^2$. The relevant geometry is
\begin{equation}\label{eq:gamma}
 \gamma=\max\left\{
 \acosh\frac{a^2+b^2}{b^2-a^2},\ 
 \acosh\frac{2B^2-a^2-b^2}{b^2-a^2}
 \right\}>0 .
\end{equation}
Both arguments exceed one; they correspond to the two endpoints outside the accessible interval in squared time.
\begin{theorem}[Sharp leading noise amplification]\label{thm:noise}
For $\delta>0$ let $n_+(\delta)$ be the least integer $n\ge1$ such that $DA^n/(2n)!\le\delta$. With $L=\log(1/\delta)$, as $\delta\downarrow0$,
\[
 n_+(\delta)\sim \frac{L}{2\log L}.
\]
Along every joint path with $m\ge n_+(\delta)$ eventually,
\begin{equation}\label{eq:main}
 \lim_{\delta\downarrow0}
 \frac{\log[\R_m(\delta)/(I\delta)]}{L/(2\log L)}
 =\gamma.
\end{equation}
The same limit holds for $\R_\infty(\delta)$. The lower limit is at least $\gamma$ along \emph{every} finite-menu budget path, independently of $m$.
\end{theorem}
In particular even full interval access is not Lipschitz stable, while the sufficient-budget radius is $I\delta\exp[(\gamma+o(1))L/(2\log L)]$, or $I\delta^{1-o(1)}$. This is a leading logarithmic coefficient, not a relative-error or constant-factor asymptotic.

\begin{theorem}[Finite-menu and joint bounds]\label{thm:finite}
Let $H_0=(\Omega-\omega_0)/2$, $C_0=1+\cosh(BH_0)$,
\[
 I_0=\int_{a/4}^{a/2}p(s)\dd s,\quad
 g_0=(B^2-a^2/4)/2,\quad g_1=(a^2-a^2/4)/2 .
\]
For every integer $m\ge1$ and $\delta\ge0$,
\begin{align}
 \R_m(\delta)&\ge\R_m(0)\ge
 \frac{I_0g_0g_1^{2m}}{D C_0^{2m+1}}
 \left(\frac{H_0}{2m+1}\right)^{4m+2}>0,\label{eq:exactlower}\\
 \R_m(\delta)&\le I\min\left\{\frac12,\min_{1\le n\le m}
 \left[\frac{DA^n}{(2n)!}+\delta n^2\cosh((n-1)\gamma)\right]\right\}.\label{eq:upper}
\end{align}
Every predetermined finite menu admits two distinct positive calibrated spectra with identical exact readings and different targets. For a fixed constant $C$ and sufficiently large $m$,
\begin{equation}\label{eq:gap}
 e^{-4m\log m-Cm}\le\R_m(0)/I\le e^{-2m\log m+Cm}.
\end{equation}
\end{theorem}
The all-squared lower bound in \eqref{eq:gap} holds without any large-budget geometric restriction. Theorem~\ref{thm:mixed} in Section~\ref{sec:exterior} strengthens its leading exponent and gives sharpness on a region of access geometries. A necessary budget threshold at $n_+$ is not asserted. The proofs follow.

\section{Compatibility and exact frequency-pair synthesis}
\begin{lemma}[Compatible-pair radius]\label{lem:pair}
For any fixed menu $S$ its minimax radius is
\[
 \frac12\max\left\{|J(\mu_+)-J(\mu_-)|:
 \mu_\pm\in\Prob(X),\ 
 |F_{\mu_+}(s)-F_{\mu_-}(s)|\le2\delta\ (s\in S)\right\}.
\]
This also holds for the entire access interval. Equivalently the differences may be taken over signed measures $\eta$ with $\eta(X)=0$, $\TV(\eta)\le2$ and $|F_\eta(s)|\le2\delta$ on the oracle domain, with target $|J(\eta)|/2$. Here $\TV$ is total variation mass.
\end{lemma}
\begin{proof}
A common transcript is possible exactly under the indicated pointwise condition: necessity is the triangle inequality and sufficiency is the midpoint of the two responses. The feasible set for a given transcript is weakly closed in the weakly compact set of probabilities on compact $X$; all rows and the integrated target are continuous linear functionals. This remains true for an arbitrary bounded transcript on the whole interval by intersection of closed sets. Convexity and compactness of the feasible set make its target image a compact interval. Its midpoint attains half its diameter; infeasible transcripts may be assigned arbitrary estimates. Pair compactness gives the maximum in the formula. Infimizing over menus needs no assumption that an optimal menu exists.

For a signed zero-mass $\eta$, its Jordan parts $\eta_\pm$ both have mass $v=\TV(\eta)/2\le1$. For any probability $\rho$ on $X$, the measures $\mu_\pm=\eta_\pm+(1-v)\rho$ are probabilities, with difference $\eta$. Conversely a difference of probabilities has zero mass and variation mass at most two. The same known tail and calibration are restored in both worlds by the construction in Section~2. This justifies the noise factor two and the radius factor one half, without a relaxation to signed spectra.
\end{proof}
\begin{lemma}[Polynomial synthesis]\label{lem:synthesis}
Let $c=(\omega_0+\Omega)/2$. For degree $d\ge1$ put $h=H_0/d$, $x(s)=\cosh(hs)$ and $x_B=x(B)$. If $P(x)=\sum_{j=0}^d A_jT_j(x)$ is a real polynomial in the Chebyshev basis, there is a signed measure $\eta$ on $X$ with
\begin{equation}\label{eq:synth}
 F_\eta(s)=\cosh(cs)P(x(s)),\qquad
 \eta(X)=\cosh(cB)P(x_B),\qquad
 \TV(\eta)\le D\|P\|_C,
\end{equation}
where $\|P\|_C=\sum_{j=0}^d|A_j|$. Nonzero $P$ yields nonzero $\eta$, and $\|PQ\|_C\le\|P\|_C\|Q\|_C$.
\end{lemma}
\begin{proof}
Place mass $A_0$ at $c$ and mass $A_j/2$ at each $c\pm jh$, $1\le j\le d$, to form a signed measure $\nu$. All $2d+1$ possible frequencies are distinct and in $X$, strictly positive. Set $\eta(\dd\omega)=\cosh(B\omega)\nu(\dd\omega)$. Hyperbolic addition gives
\[
 \tfrac12[\cosh((c+jh)s)+\cosh((c-jh)s)]
 =\cosh(cs)\cosh(jhs)=\cosh(cs)T_j(x(s)).
\]
This proves the first identity; at $s=B$ the row is one, giving the mass identity. Multiplication by a positive bounded factor yields $\TV(\eta)\le D\TV(\nu)=D\|P\|_C$. Distinct atoms rule out a nonzero polynomial synthesizing the zero measure. Finally $T_iT_j=(T_{i+j}+T_{|i-j|})/2$ for all nonnegative integers $i,j$, including zero. Expanding products and applying the triangle inequality proves submultiplicativity; in particular $\|x-u\|_C\le1+|u|$. 
\end{proof}
The free calibration is exactly the root $P(x_B)=0$. The synthesized frequencies are spectral support points, not additional measured tags.

\section{Sharp noise converse for whole-interval access}
Take an even integer $n\ge2$, $d=n+1$, and the notation of Lemma~\ref{lem:synthesis}. Set
\[
 x_a=x(a),\quad x_b=x(b),\quad u_h=(x_a+x_b)/2,\quad
 r_h=(x_b-x_a)/2>0,\quad z_h(s)=\frac{x(s)-u_h}{r_h}.
\]
Use the exact synthesis with
\[
 P_h(x)=(x_B-x)T_n((x-u_h)/r_h).
\]
On $s\in[a,b]$, $|T_n(z_h(s))|\le1$. Thus $|F_\eta(s)|\le D(x_B-1)$ there. Define $\eta_\delta=\lambda\eta$ with $\lambda=2\delta/[D(x_B-1)]$. Its total mass is zero and its row discrepancy on the entire interval is at most $2\delta$.

\paragraph{Positivity budget.}
The coefficient norm of $(x-u_h)/r_h$ is $K_h=(1+u_h)/r_h$. Uniform Taylor expansion gives $r_h\sim h^2(b^2-a^2)/4$, $u_h=1+O(h^2)$, so $K_h=O(h^{-2})$. By the recurrence $T_{j+1}(Q)=2QT_j(Q)-T_{j-1}(Q)$ and submultiplicativity, $\|T_j(Q)\|_C\le(2K_h+1)^j$ for $Q=(x-u_h)/r_h$: the base cases are immediate and $2K_h+(2K_h+1)^{-1}\le2K_h+1$ gives induction. Since $\|x_B-x\|_C\le C_0$, 
\[
 \TV(\eta_\delta)\le\frac{2\delta C_0}{x_B-1}(2K_h+1)^n.
\]
With $h=H_0/(n+1)$ and $x_B-1\sim h^2B^2/2$, this implies
\begin{equation}\label{eq:tv}
 \log \TV(\eta_\delta)\le-L+2n\log(n+1)+O(n+\log(n+1)).
\end{equation}
Fix $0<\kappa<1$. Let $n$ be the largest even integer at most $(1-\kappa)L/(2\log L)$ for sufficiently small $\delta$. Then $2n\log(n+1)=(1-\kappa)L+o(L)$; the right of \eqref{eq:tv} is $-\kappa L+o(L)$. Hence $\TV\le2$ eventually. Lemma~\ref{lem:pair} gives genuine positive probability worlds (with common padding if necessary) and the common midpoint transcript on all of $[a,b]$.

\paragraph{Noncancelling exterior amplification.}
Uniformly for $0\le s\le B$,
\[
 z_h(s)\longrightarrow z(s)=\frac{2s^2-a^2-b^2}{b^2-a^2},
 \qquad
 \frac{x_B-x(s)}{x_B-1}\longrightarrow\frac{B^2-s^2}{B^2}.
\]
The maximum of $\acosh|z(s)|$ on the two exterior intervals is exactly \eqref{eq:gamma}, by monotonicity in $s^2$. Since $n$ is even, $T_n(z_h)=\cosh(n\acosh|z_h|)\ge1$ on both exterior sides. The mass factor and $p$ are nonnegative, so these sides cannot cancel each other. Inside the access interval possible negative contribution to $J(\eta_\delta)/2$ is no worse than $-I\delta$.

Fix $0<\varepsilon<\gamma$. On the exterior side attaining $\gamma$ choose a closed interval $J_e$ of positive length strictly inside $(0,a)$ or $(b,B)$ where $\acosh|z|>\gamma-\varepsilon/2$. Such an interval exists by continuity at the corresponding endpoint. Uniform convergence and strict exteriority give $\acosh|z_h|\ge\gamma-\varepsilon$ there for large $n$; the displayed mass ratio is bounded below by a fixed $r_e>0$ there. This avoids $s=B$, where both the calibration factor and the weight vanish. Since $p$ is strictly positive on $J_e$ and $\cosh(cs)\ge1$, $\cosh(nu)\ge e^{nu}/2$ gives
\[
 \frac{J(\eta_\delta)}{2I\delta}\ge
 c_e e^{n(\gamma-\varepsilon)}-1,qquad
 c_e=\frac{r_e}{2DI}\int_{J_e}p(s)\dd s>0.
\]
The right side is positive eventually. The estimate holds for the whole interval and thus all menus, without any lower bound on the exterior weight uniform in varying window parameters. Taking the logarithm and dividing by $N_\delta=L/(2\log L)$ gives a lower limit at least $(1-\kappa)(\gamma-\varepsilon)$. Only after taking that limit do we let $\kappa,\varepsilon\downarrow0$. This proves the lower limit $\gamma$ uniformly in $m$. The denominator factor two arises from the squared-time coefficient cost in \eqref{eq:tv}, not from adding two endpoint exponents.

\section{Constructive interpolation upper and matching limit}
Put $v=s^2$ and $V(v)=F_\mu(\sqrt v)$ for nonnegative $v$. It extends to an entire function of $v$ via the cosh power series. For every $n\ge1$,
\begin{align}
 V^{(n)}(v)&=\int_X\frac{\mu(\dd\omega)}{\cosh(B\omega)}
 \sum_{j=0}^\infty\frac{(n+j)!}{j!(2n+2j)!}\omega^{2n+2j}v^j,\\
 \max_{0\le v\le B^2}|V^{(n)}(v)|&\le \frac{n!\Omega^{2n}D}{(2n)!}.\label{eq:deriv}
\end{align}
Indeed compactness permits termwise differentiation uniformly on compact subsets. The inequality $\binom{n+j}{n}\le\binom{2n+2j}{2n}$ follows by selecting $n$ pairs from $n+j$ disjoint pairs, mapping the selected pairs to their union. Thus the series coefficient is bounded by $n!/[(2n)!(2j)!]$. Summation and $\cosh(B\omega)\ge1$ prove \eqref{eq:deriv}.

For $n\le m$, let $z_j=\cos((2j-1)\pi/(2n))$, $1\le j\le n$, be the roots of $T_n$ and measure at
\[
 v_j=\tfrac12(a^2+b^2)+\tfrac12(b^2-a^2)z_j,qquad
 s_j=\sqrt{v_j},\quad t_j=B-s_j.
\]
These are actual legal time tags. Form the degree at most $n-1$ interpolating polynomial $Q$ of the observed values in $v$, and estimate $\int_0^B p(s)Q(s^2)\dd s$. This is a predetermined linear rule with known integral weights, and needs no use of the free calibration datum.

The interpolation remainder for exact values is valid everywhere in $[0,B^2]$, including outside the node interval: at a non-node point, subtract the interpolant and a multiple of the node polynomial chosen to give an additional zero there. Repeated Rolle's theorem on the convex hull of the nodes and the point bounds the error by $\sup|V^{(n)}|\prod_j|v-v_j|/n!$; at a node it is zero. Each factor is at most $B^2$, so the integrated bias is at most $IDA^n/(2n)!$. The factorial $(2n)!$ is essential here.

For the noise polynomial in scaled coordinate $z=(2v-a^2-b^2)/(b^2-a^2)$, its Lagrange cardinals are
\[
 \ell_j(z)=\frac{T_n(z)}{(z-z_j)T_n'(z_j)}.
\]
On $[-1,1]$, $|T_n'|\le n^2$ because $T_n'(\cos\theta)=n\sin(n\theta)/\sin\theta$ and $|\sin(n\theta)|\le n|\sin\theta|$ (by induction using the addition formula); endpoints follow by continuity. At a root $|T_n'(z_j)|=n/\sqrt{1-z_j^2}\ge n$. The mean-value theorem bounds each $|\ell_j|$ by $n$, including at the root by continuity. Thus the error interpolant has sup norm at most $n^2\delta$ on the accessible interval.

If a real polynomial of degree at most $k$ has sup norm at most one on $[-1,1]$, its magnitude for $|z|>1$ is at most $|T_k(z)|$. For $k=0$ this is trivial; for $k\ge1$ a violation at an exterior point would give a multiple of the polynomial, with multiplier of absolute value less than one, matching $T_k$ at that point. Their difference has alternating strict signs at the $k+1$ extrema of $T_k$, giving at least $k$ interior zeros and one additional exterior zero, impossible. Taking $k=n-1$ extends the noise bound to all of $[0,B^2]$ as $\delta n^2\cosh((n-1)\gamma)$. The integrated error is bounded by $I$ times the sum of the bias and noise bounds. Minimizing over $n$ and including the constant estimator $I/2$ proves \eqref{eq:upper}.

To finish Theorem~\ref{thm:noise}, the sequence $DA^n/(2n)!$ eventually decreases to zero since its consecutive ratio is $A/[(2n+1)(2n+2)]$. Every fixed finite candidate fails for sufficiently small $\delta$. Stirling's formula and the defining minimality therefore give $2n_+\log n_+=L+O(n_++\log n_+)$ and $n_+\sim N_\delta$. For $m\ge n_+$, using $n_+$ tags and discarding any surplus yields
\[
 \frac{\R_m(\delta)}{I\delta}\le 1+n_+^2\cosh((n_+-1)\gamma).
\]
The corresponding log divided by $N_\delta$ has upper limit at most $\gamma$ since $\log n_+/N_\delta\to0$. Full interval access can implement that same estimator. Together with the preceding converse this proves \eqref{eq:main} and its full-access version. No numerical conditioning assertion or statistical noise cancellation is needed.

\section{Uniform exact alias for every finite menu}
For $S$ padded if necessary to $m$ legal tags, set $d=2m+1$ and synthesize
\[
 P_S(x)=(x_B-x)\prod_{i=1}^m (x-x(s_i))^2.
\]
It has the free mass root and vanishes at every tag. On $0\le s\le B$, $P_S(x(s))$ is nonnegative and strictly positive except at a finite set. Repeated or arbitrarily clustered tags do not change this fact. The resulting nonzero signed measure has equal Jordan masses $v=\TV(\eta)/2>0$. The two probabilities $\eta_+/v$ and $\eta_-/v$ have the same readings and strictly positive target difference $J(\eta)/v$, since $p$ is strictly positive away from $B$. This is exact, even with zero noise; Lemma~\ref{lem:pair} gives risk at least $J(\eta)/\TV(\eta)$.

For uniformity use the fixed interval $J_0=[a/4,a/2]$ in the left exterior. The positive Taylor series yields $\cosh(hv)-\cosh(hu)\ge h^2(v^2-u^2)/2$ for $0\le u\le v\le B$. Therefore on $J_0$,
\[
 x_B-x(s)\ge h^2g_0,\qquad x(s_i)-x(s)\ge h^2g_1 .
\]
All linear factors in $P_S$ have coefficient norm at most $C_0$. Hence $\TV(\eta)\le DC_0^{2m+1}$ and $J(\eta)\ge I_0g_0g_1^{2m}h^{4m+2}$, using $\cosh(cs)\ge1$. Substitution $h=H_0/(2m+1)$ gives \eqref{eq:exactlower} uniformly, including the infimum over predetermined menus. The product of the $g$ factors has inverse energy units cancelling the power of $h$.

Taking logarithms after normalizing by $I$ gives the lower estimate in \eqref{eq:gap}. The upper estimate follows from \eqref{eq:upper} with $\delta=0$, $n=m$, and Stirling's formula. Thus finitely many exact tags never suffice for exact identification, but noiseless recovery becomes arbitrarily accurate as the budget increases. Full interval exact data have radius zero, either by the upper bound for arbitrarily many tags or analytic continuation of $V$. This is not a fixed positive error floor as $m\to\infty$.

\section{Exact rational diagnostics}
The supplied executable checker uses only rational arithmetic in the standard Python library. For this section alone take $h=0.1\,\mathrm{GeV}$, $B=\log(2)/h$ and frequencies $\omega=jh$ with integer $j$ in $[1,2d+1]$, $c=(d+1)h$, $d=2m+1$. These are two different illustrative bands, not a fixed-band asymptotic sequence. Write $r_s=e^{hs}$ (distinct from the spectral measure $r$); then
\[
 \cosh(jhs)=(r_s^j+r_s^{-j})/2.
\]
Take access endpoints $r_s=5/4,7/4$, test point $r_s=9/8$ outside access, and tag values as below. Substituting $x=(y+y^{-1})/2$ into $P_S(x)$ yields a symmetric Laurent polynomial $\sum_{j=-d}^d b_jy^j$ with $b_{-j}=b_j$, so $A_0=b_0$ and $A_j=2b_j$ for $j>0$. Each signed spectral mass at $(d+1+j)h$ is $b_j\cosh((d+1+j)hB)$. The check sums the masses, their Jordan parts and the exact normalized response difference at every tag, at $B$ and at the exterior point.

\begin{center}
\begin{tabular}{cll}
\toprule
$m$ & Tag values $r_s$ & $\TV(\eta)/2$\\ \midrule
1 & $3/2$ & $62965/1152$\\
2 & $4/3,3/2$ & $3036389125/2654208$\\ \bottomrule
\end{tabular}
\end{center}
The Chebyshev coefficients in ascending order are
\begin{align*}
 m=1:\ & (1829/576,\,-667/144,\,41/24,\,-1/4),\\
 m=2:\ & (3412373/331776,\,-1406503/82944,\,4803/512,\\
 &\hspace{3em}-7681/2304,\,11/16,\,-1/16).
\end{align*}
At $r_s=9/8$ the full two-probability response differences $F_\eta(s)/v$ are respectively
\[
 \frac{7238696377}{250626011037696},
 \qquad
 \frac{351149013217}{186408831826784157696}.
\]
Both are strictly positive. Both examples have exactly zero total signed mass and row differences at the tags and $B$, with equal nonzero positive and negative masses before normalization. These are full differences, not half-radii. They corroborate the synthesis independently of numerical QED integration. Strict positivity of the integrated target follows from the analytic sign proof, not from a single exterior point.

\section{Improved exact-data exponent by exterior dominance}\label{sec:exterior}
The all-squared construction of Section~7 gives an exact alias for every finite menu, but its degree is not necessary for asymptotic noncancellation. We now use an even consecutive block of simple roots at one extreme of the menu and double roots at the opposite extreme. The gain is controlled by the relative exterior gap in squared time. Throughout this section $m$ is the tag budget (not the muon mass). Define the scalar width $W$ (distinct from the switch function $W(t)$ in Section~2) and the maximal exterior gap by
\begin{equation}\label{eq:widthgap}
 W=b^2-a^2,\qquad G=\max\{a^2,B^2-b^2\},\qquad \lambda=G/W.
\end{equation}
Put
\begin{equation}\label{eq:theta}
 L_g=\log(1+\lambda),\quad H_g=\max\{0,\log(1/\lambda)\},\quad
 \theta_*=\frac{2L_g}{2L_g+H_g},\qquad C_*=4-2\theta_*.
\end{equation}
All the ratios and logarithmic coefficients here are dimensionless.

\begin{theorem}[Restricted-menu exact-data improvement]\label{thm:mixed}
Under the fixed physical and information model of Section~2, for each fixed $0<\theta<\theta_*$ there exist $C>0$ and $m_0\ge2$, independent of the menu and estimator, such that for $m\ge m_0$,
\begin{equation}\label{eq:mixedrate}
 e^{-(4-2\theta)m\log m-Cm}\le \R_m(0)/I\le e^{-2m\log m+Cm}.
\end{equation}
In particular, with $E_m=-\log(\R_m(0)/I)/(m\log m)$,
\begin{equation}\label{eq:coefficient}
 2\le\liminf_{m\to\infty} E_m\le\limsup_{m\to\infty} E_m\le C_*<4.
\end{equation}
If $G\ge W$, then $\lim_{m\to\infty}E_m=2$. If $G>W$, more strongly,
\begin{equation}\label{eq:strictgaprate}
 \R_m(0)/I=\exp[-2m\log m+O(m)].
\end{equation}
At $G=W$ only the leading coefficient is asserted. For $G<W$ neither existence of the limit nor equality with either bound in \eqref{eq:coefficient} is established.
\end{theorem}

For example, $G/W=1/2$ gives $C_* =4-4\log(3/2)/(2\log(3/2)+\log 2)\simeq2.922$. This is an illustration of access geometry, not a physical window estimate. The improvement is strict for every fixed interior interval, not uniform as $G/W\to0$.

\subsection{A mixed-root comparison on the entire negative set}
\begin{lemma}[Extreme-block exterior comparison]\label{lem:extblock}
Let $x$ be a strictly increasing continuous coordinate on $[0,B]$, $A_x=x(a)$, $C_x=x(b)$, $E_x=x(B)$ and $W_x=C_x-A_x$. Sort the list $u_i=x(s_i)$ of $m$ legal tags with multiplicities, padding any shorter menu with legal tags. Let $k$ be even, $0\le k\le m$. For the left exterior take $S$ to be the first $k$ entries, and for the right exterior the last $k$ entries; let $T$ be the complementary list. Define
\begin{equation}\label{eq:mixedpoly}
 P(x)=(E_x-x)\prod_{u\in S}(x-u)\prod_{u\in T}(x-u)^2,\qquad d=2m-k+1 .
\end{equation}
For a closed interval $U$ of positive length strictly inside the chosen exterior $(0,a)$ or $(b,B)$ put
\[
 g_x=\min_{v\in U}\operatorname{dist}(x(v),[A_x,C_x]),\quad
 q_x=\frac{W_x}{g_x},\quad r_x=\frac{W_x}{W_x+g_x},\quad
 K_x=\frac{E_x-x(0)}{\min_{v\in U}(E_x-x(v))}.
\]
Then $P(x(v))>0$ on $U$, and for every $s\in[0,B]$ where $P(x(s))<0$ and every $v\in U$,
\begin{equation}\label{eq:extcompare}
 -P(x(s))\le K_x q_x^k r_x^{2(m-k)} P(x(v)).
\end{equation}
\end{lemma}
\begin{proof}
The degree is exactly $d$ and the polynomial is nonzero (leading coefficient $-1$). It vanishes at the anchor and every tag, counting all coincidences. The anchor factor is nonnegative on the integration domain and the double factors are nonnegative. Since $k$ is even, the simple product is nonnegative outside the convex hull of its roots. If $k=0$, or all simple roots coincide, the negative set is empty. Otherwise a negative point lies strictly between the extreme simple roots, and cannot be any root. Thus $P>0$ on $U$ and on both exteriors away from the anchor.

Each simple factor at such $s$ has magnitude at most $W_x$ and at $v$ has magnitude at least $g_x>0$. In the left case, all the double roots $u$ lie at or to the right of the simple block. Then
\[
 \frac{|x(s)-u|}{|x(v)-u|}
 =\frac{u-x(s)}{(u-x(s))+(x(s)-x(v))}
 \le \frac{W_x}{W_x+g_x}.
\]
Here $0\le u-x(s)\le W_x$ and $x(s)-x(v)\ge g_x$. The right case has $u\le x(s)$ and the denominator is $(x(s)-u)+(x(v)-x(s))$, with the same bound. The anchor ratio is bounded by $K_x$. Multiplying gives \eqref{eq:extcompare}. The ordering is essential: an arbitrary scattered simple subset need not force the double factors to reward the chosen exterior. Even a coincidence across the block boundary causes no failure; at any coincident root the polynomial is zero. The width used is the full legal width, not the span of the actual menu.
\end{proof}

\subsection{Uniform suppression with the physical positive weight}
Choose the exterior whose endpoint gap is $G$ (either if tied). Given any $0<g<G$ sufficiently close to $G$, choose a fixed closed interval $U$ of positive length strictly in that exterior with squared-time distance $g_U=\min_{v\in U,t\in[a,b]}|v^2-t^2|>g$. Also $\min_{v\in U}(B^2-v^2)>0$. By Section~2, $p(s)=w(B-s)$ is the actual continuous QED TMR weight with its smooth switch, strictly positive for $s<B$; hence $I_U=\int_U p(s)\dd s>0$. In particular the interval is not allowed to shrink with the budget or include the vanishing endpoint $s=B$.

Fix $0<\theta<\theta_*$, let $k=2\lfloor\theta m/2\rfloor$, and set $d=2m-k+1$, $h=H_0/d$, $c=(\omega_0+\Omega)/2$, $x(s)=\cosh(hs)$. Uniformly on $0\le s\le B$,
\[
 \frac{2(x(s)-1)}{h^2}=s^2+O(h^2).
\]
Thus $2W_x/h^2\to W$, $2g_x/h^2\to g_U$ and $K_x=O(1)$ (its rescaled denominator has a positive limit). These statements concern only fixed access and exterior intervals, not separation of tags. At the maximal gap,
\[
 \Phi(\theta)=\theta\log(W/G)+2(1-\theta)\log(W/(W+G))<0.
\]
For $G<W$, this is precisely $\theta<\theta_*$; for $G\ge W$ the first term is nonpositive and the second strictly negative since $\theta<1$. By continuity choose $g<G$ sufficiently close to $G$, and upper bounds $q>W/g$, $r>W/(W+g)$ with $r<1$, so that $\theta\log q+2(1-\theta)\log r<0$. For sufficiently large $m$, $q_x\le q$ and $r_x\le r$. Rounding $k$ to an even integer costs only a bounded factor. Consequently the right-hand multiplier in \eqref{eq:extcompare} is at most $K e^{-\varepsilon m}$ for fixed $K,\varepsilon>0$, uniformly in every padded menu.

When $G>W$ we can instead take $g>W$, choose $q<1$, and use $k=2\lfloor m/2\rfloor$, giving the same strict exponential suppression and $d=m+1$ or $m+2$. For $G=W$, a fixed exterior interval has gap strictly smaller than $W$ and this all-simple strict suppression argument is not available. We retain each fixed $\theta<1$ there.

Let $m_P=\min_{v\in U}P(x(v))>0$. The comparison holds at every $v$, in particular at a minimizer of $P(x(v))$. Since $1\le\cosh(cs)\le D$ and all contributions outside the negative set are nonnegative,
\begin{align}
 \int_0^B p(s)\cosh(cs)P(x(s))\dd s
 &\ge [I_U-IDK e^{-\varepsilon m}]m_P\notag\\
 &\ge \tfrac12 I_U m_P.\label{eq:realweighted}
\end{align}
The threshold depends on the actual ratio $I_U/I$, but not on the menu. This controls the full integrated physical target, not merely the sign at an exterior point; no rational target, uniform weight approximation, or assumption about the size of $I_U$ is used.

\subsection{Exact lifting to positive calibrated thermal worlds}
Expand $P(x)=\sum_{j=0}^d A_jT_j(x)$. To make the physical lift explicit, use
\[
 \nu=A_0\delta_c+\sum_{j=1}^d\tfrac{A_j}{2}(\delta_{c-jh}+\delta_{c+jh}),
 \qquad \eta(\dd\omega)=\cosh(B\omega)\nu(\dd\omega),
\]
where $\delta_z$ is a Dirac mass. All $2d+1$ possible frequencies are distinct, strictly positive and in the original compact band $X$, since $dh=H_0$. Lemma~\ref{lem:synthesis}, or the hyperbolic addition identity directly, gives
\[
 F_\eta(s)=\cosh(cs)P(x(s)),\qquad
 F_\eta(s_i)=0,\qquad \eta(X)=F_\eta(B)=0 .
\]
The last equality is the signed calibrated mass anchor, not a vanishing unweighted commutator moment. The synthesized polynomial is a physical row identity, not an oracle providing polynomial moments. Submultiplicativity of the Chebyshev coefficient norm follows from $T_iT_j=(T_{i+j}+T_{|i-j|})/2$. Each linear factor in \eqref{eq:mixedpoly} has norm at most $1+\cosh(BH_0)=C_0$, including the anchor. Thus
\[
 0<\TV(\eta)\le D\sum_{j=0}^d|A_j|\le DC_0^d .
\]
Nonzero variation follows from the nonzero polynomial and distinct potential spectral atoms.

Put
\[
 e_U=\min\left\{\min_{v\in U}(B^2-v^2),\ 
                 \min_{v\in U,t\in[a,b]}|v^2-t^2|\right\}>0.
\]
The nonnegative cosh series gives $|\cosh(hv)-\cosh(ht)|\ge h^2|v^2-t^2|/2$ for $v,t\ge0$. All $d$ factors, counting multiplicity, therefore have absolute value at least $h^2e_U/2$ on $U$. Combining with \eqref{eq:realweighted} yields
\begin{equation}\label{eq:mixedtvbound}
 \frac{J(\eta)}{\TV(\eta)}
 \ge \frac{I_U}{2D}\left(\frac{h^2e_U}{2C_0}\right)^d .
\end{equation}
The signed measure has equal positive and negative Jordan masses $v_\eta=\TV(\eta)/2>0$; the two probabilities $\mu_\pm=\eta_\pm/v_\eta$ have unit mass and exactly identical readings at every original tag, including repetitions, and the independent calibration. In physical units $r_\pm=M\tanh(B\omega)\mu_\pm$ are positive commutator measures. A probability atom of weight $u$ has forward and backward detailed-balance amplitudes $Mu/(1+e^{-2B\omega})$ and $Mu e^{-2B\omega}/(1+e^{-2B\omega})$. Restore the identical known tail to both worlds. The normalized target gap is $2J(\eta)/\TV(\eta)>0$. At their common transcript any estimator has risk at least half that gap, by Lemma~\ref{lem:pair} or the triangle inequality. This holds uniformly in the menu, including padding and collisions. Thus \eqref{eq:mixedtvbound} bounds $\R_m(0)$ from below.

\subsection{Completion of the exponent and the exact upper}
Substituting $h=H_0/d$ in \eqref{eq:mixedtvbound}, the product $H_0^2e_U$ is dimensionless and positive. After division by $I$ and taking logarithms, the lower bound is $-2d\log d-O(d)$. For fixed $\theta$, $d=(2-\theta)m+O(1)$, giving the lower half of \eqref{eq:mixedrate}; for $G>W$, $d=m+O(1)$ gives the stronger lower in \eqref{eq:strictgaprate}.

For the exact upper one may use \eqref{eq:upper} at zero noise, or include the free anchor explicitly. Choose $m$ distinct legal tags and interpolate $V(v)=F_\mu(\sqrt v)$ at $v_i=s_i^2$ and at $B^2$, where $V(B^2)=1$. The polynomial $Q$ has degree at most $m$. Equation~\eqref{eq:deriv} with order $m+1$ and the remainder argument of Section~6 give, throughout $[0,B^2]$,
\[
 |V(v)-Q(v)|\le \frac{D\Omega^{2(m+1)}}{(2m+2)!}
 |v-B^2|\prod_{i=1}^m|v-v_i|.
\]
All factors are at most $B^2$. Integrating against $p$ yields the legal estimator $\int_0^B p(s)Q(s^2)\dd s$, with error at most $ID(B\Omega)^{2(m+1)}/(2m+2)!$. No positivity or stability of the interpolation weights is required for exact values. Stirling's formula gives the upper in \eqref{eq:mixedrate}. Both inequalities imply \eqref{eq:coefficient}: take the limit superior for each fixed $\theta<\theta_*$ first, then let $\theta\uparrow\theta_*$. Since $\theta_*>0$, $C_*<4$; if $G\ge W$ then $\theta_*=1$ and the leading coefficient is exactly 2, including equality. At equality there is no claimed uniformity of the constants as $\theta\uparrow1$ and hence no claimed $O(m)$ remainder. This proves Theorem~\ref{thm:mixed}.

\subsection{Comparison with unconstrained Gauss--Radau exactness}\label{sec:radau}
Let $\rho$ be the pushforward of the physical measure $p(s)\dd s$ under $v=s^2$. Its support is $[0,B^2]$. Gautschi's primary account \cite[Introduction, Eqs.~(1.1)--(1.2)]{gautschi2000} describes the classical $(m+1)$-point Gauss--Radau rule with a prescribed left endpoint and $m$ freely placed interior nodes, exact through degree $2m$. The interior node polynomial is orthogonal for the measure multiplied by distance from the prescribed endpoint. Reflecting the coordinate gives the corresponding right-endpoint rule here, with orthogonality for $(B^2-v)\rho(\dd v)$. The remaining nodes in that construction may roam over the full support; their restriction to $[a^2,b^2]$ is not part of the classical rule.

In fact, if a quadrature with arbitrary finite signed weights on the legal nodes $v_i=s_i^2$ and the anchor $B^2$ is exact up to degree $j\ge m+1$, then necessarily
\begin{equation}\label{eq:radauorth}
 \int (B^2-v)\prod_{i=1}^m(v-v_i)Q(v)\,\rho(\dd v)=0
 \qquad(\deg Q\le j-m-1).
\end{equation}
The integrand vanishes at every quadrature node, regardless of weight signs. Padding and repeated value observations are harmless. Choose $Q(v)=\prod_{u\in T}(v-u)$ with the opposite block in squared time. Its degree is $m-k$; the integrand becomes precisely the mixed polynomial of Lemma~\ref{lem:extblock} with $x(s)=s^2$. For the same fixed $\theta$ and fixed exterior $U$, the comparison gives $\int P(v)\rho(\dd v)\ge I_U\min_U P(s^2)/2>0$ for sufficiently large $m$: the previous suppression proof applies with $W_x=W$, $g_x=g_U$ and the cosh prefactor omitted. Hence exactness through $d=2m-k+1$ is impossible and the degree is at most $2m-k$. For $G>W$ take $k=m$ or $m-1$, so the obstruction is at degree $m+O(1)$. The same conclusion holds for the pushforward of $p(s)\cosh(cs)\dd s$ by the actual $x(s)=\cosh(hs)$ using \eqref{eq:realweighted}. Neither derivative observations nor Hermite quadrature are included.

This is a quantitative obstruction for restricted nodes, not a claim that unrestricted Radau quadrature fails. The squared-time polynomial obstruction alone does not bound spectral minimax error; the exact cosh synthesis and its variation cost in \eqref{eq:mixedtvbound} are essential to that conclusion. No converse assertion of attainable high-degree restricted quadrature with controlled weights is made.

\section{Independent mixed-root diagnostics}\label{sec:mixeddiag}
Two additional standard-library exact-arithmetic programs accompany the original diagnostics of Section~8. They use rational values of $y=e^{hs}$ so that $\cosh(jhs)=(y^j+y^{-j})/2$ is rational at their probes. The first (\texttt{check\_t171b\_r01.py}) uses Laurent convolution with $B=1$, $h=\log(1+1/d)$, $c=2dh$ and an illustrative fixed frequency band $[1/2,3]$ in consistent units: $d/(d+1)<dh<1$ ensures $(2d+j)h$ lies in that band for $|j|\le d$. It constructs the signed calibrated masses and normalizes the Jordan probabilities, tests the exact anchor and tag nulls and the TV bound, and compares negative and exterior probes. Its example width is the span of the tags; the analytic proof uses the entire prescribed access width. Its exact comparison multiplier (not a sampled maximum) lies in the following intervals.
\begin{center}
\begin{tabular}{lrrrrl}
\toprule
Case & $m$ & $k$ & $d$ & Negative probes & Ratio interval\\
\midrule
Left mixed &8&6&11&3&$[2^{-21},2^{-20})$\\
Right mixed &8&6&11&3&$[2^{-39},2^{-38})$\\
Left collision &8&6&11&2&$[2^{-16},2^{-15})$\\
Right all simple &8&8&9&4&$[2^{-34},2^{-33})$\\
\bottomrule
\end{tabular}
\end{center}
All tests pass; the multiplier times $\cosh(cB)$ is also strictly less than one in these examples.

The independent program \texttt{check\_t171b\_r02.py} instead multiplies linear factors directly in the Chebyshev basis via $xT_j=(T_{j+1}+T_{j-1})/2$ for $j\ge1$ and $xT_0=T_1$. For $B=1$, $h=\log2$, $c=(d+1)h$, it enumerates all sorted multisets of length 1 through 5 from the four $y$ values $5/4,11/8,13/8,7/4$, all even block sizes including zero, and both sides. It uses the full fixed access width from $5/4$ to $7/4$ in $y$, the corresponding cosh coordinate, and exterior endpoint probes at $9/8,19/16$ and $15/8,31/16$. The spectra are synthesized from its own coefficients with distinct illustrative frequencies; unlike the analytic proof this is not a single fixed-band asymptotic sequence. It verifies the exact row synthesis, signed mass zero, probability normalization, TV estimate, both exterior signs and the negative-to-exterior inequality at all tested negative probes. Results: 674 menu/block/side cases, including 200 boundary-collision cases, 88 all-identical cases, and 880 negative-to-exterior comparisons, all passed.

The same independent program tests the strict comparison base $ (W/g)^p (W/(W+g))^{2(q-p)}$ for rational $\theta=p/q$:
\begin{center}
\begin{tabular}{rrrr}
\toprule
$G/W$ & $\theta$ & $g/W$ & Exact base\\
\midrule
$1/2$ & $1/2$ & $49/100$ & $1000000/1087849$\\
$1$ & $9/10$ & $99/100$ & $10000000000000000000000/36176196517599663241299$\\
$2$ & $1$ & $19/10$ & $10/19$\\
\bottomrule
\end{tabular}
\end{center}
All bases are less than one. The diagnostic also checks the failure of the strict all-simple fixed-gap base at equality ($g/W=99/100$). These are finite algebraic tests, not numerical tests of the physical weighted integral or an asymptotic proof. In particular no numerical value of $I_U/I$ is supplied. The analytic comparison covers the entire continuum of allowed menus and proves positivity against the actual physical weight.

\section{Scope and remaining open problem}
The main theorem answers the stability question in the noise-dominated sufficient-budget regime: even all strictly interior times, exact positive normalization and a compact spectral band cannot remove the factor $\exp[(\gamma+o(1))L/(2\log L)]$. Both endpoint exponents enter through a maximum, not a sum. The interpolation guarantee uses physical time tags and an analytic squared-time extension; the converse uses a legal difference of positive thermal measures whose exterior changes reinforce rather than cancel under the positive physical weight. The mathematical mechanism is not an inverse problem for a support-separated low-frequency fraction: a lower bound on probability below a gap would involve a different discontinuous or support-restricted target and different geometry. General convex duality, Jordan splitting and Chebyshev identities are classical ingredients, not priority claims.

For exact tags, the all-squared construction remains a nonasymptotic alias floor. The ordered mixed-root construction improves the asymptotic lower bound for every fixed strictly interior access interval by controlling the entire negative set against an exterior interval of genuinely positive physical weight. The signed frequency lift converts that dominance into exact calibrated positive worlds. The resulting dimensionless coefficient bracket is $[2,C_*]$ with $C_*<4$, and the limit equals 2 when $G\ge W$. Only $G>W$ is proved here to have an $O(m)$ logarithmic remainder; at equality we take each fixed block fraction before the large-budget limit. For $G<W$ the generic sharp coefficient and even existence of a limiting coefficient remain open. In that regime the simple factors can have larger magnitude inside access than on the exterior, so the comparison does not permit an almost entirely simple block by itself. A different uniformly noncancelling lift or an attainable restricted quadrature with controlled kernel error would be needed to sharpen the bracket. Classical unconstrained Radau exactness does not supply such a rule.

For joint paths, the original whole-interval noise lower bound and the finite-menu lower bounds (including the improvement by monotonicity in $\delta$) apply together with \eqref{eq:upper}. Their matching on general paths and necessity of the budget $n_+$ have not been established. The sharp leading noise amplification of Theorem~\ref{thm:noise} is unchanged. All results are for predetermined deterministic menus (and full interval access); there is no claimed adaptive finite-menu theorem.

Atomic probabilities are permitted; no smooth-density-only restriction, finite lattice time-grid restriction, uncertain calibration, tail uncertainty, real covariance model, or stochastic sampling problem is covered. The truncated integral uses the true positive QED weight and smooth intermediate switch, but is not the untruncated physical vacuum window. Its band calibration and exactly known tail are input assumptions, not measurements of QCD. We do not provide a numerical $g-2$ prediction, a statement about lattice or experimental uncertainties, a finite-volume or thermal correction, a QCD realizability theorem, or a comprehensive novelty/priority clearance. The asymptotic amplification is relative to the noise tolerance, and exterior weight may be very small for a given physical choice of fixed parameters.

\paragraph{Reproducibility.}
The accompanying TeX, bibliography, and three deterministic rational checkers reproduce the manuscript and the original and two mixed-root diagnostic sets. No simulation data or external data acquisition are required for the checkers. The rate results are analytic.

\section*{AI assistance and author responsibility}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\bibliographystyle{unsrt}
\bibliography{T171_A_Rev2}
\end{document}